\documentclass[reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{
  pdftitle={Hamiltonian Row Cycles in Almost Every Random Latin Square},
  pdfauthor={Linh V. H. Le},
  hidelinks
}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Unif}{Unif}
\DeclareMathOperator{\sw}{sw}
\newcommand{\dtv}{\operatorname{d}_{\mathrm{TV}}}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{\mathcal P}
\newcommand{\DD}{\mathcal D}
\newcommand{\E}{\mathbb E}
\newcommand{\bL}{\mathbf L}
\newcommand{\bsig}{\boldsymbol\sigma}
\newcommand{\ts}{\tilde\sigma}
\newcommand{\eps}{\varepsilon}
\newcommand{\Etyp}{\mathcal E_{\mathrm{typ}}}
\newcommand{\Ecyc}{\mathcal E_{\mathrm{cyc}}}
\newcommand{\Eit}{\mathcal E_{\mathrm{it}}}
\newcommand{\Gmax}{\mathcal G_{\max}}
\newcommand{\Rrem}{R_{\mathrm{rem}}}

\title{Hamiltonian Row Cycles in Almost Every Random Latin Square}
\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}
\date{}

\begin{document}

\begin{abstract}
Gill, Mammoliti, and Wanless conjectured that asymptotically almost all
Latin squares of order $n$ contain a row cycle of length $n$. We prove
this together with their prediction that such Hamiltonian row cycles are
typically linear in number: if $H(\bL)$ counts the pairs of rows of a
uniformly random Latin square $\bL$ that form a single $n$-cycle, then
$\E H(\bL)=(1+O(n^{-c}\log^2n))\,en/2$ and
$\Var H(\bL)=O(n^{2-c}\log^2 n)$ for an absolute constant $c>0$, so
$\Pr[H(\bL)=0]=O(n^{-c}\log^2n)$. The argument builds on the two-row
theory of Kopfov\'a, Kwan, Montgomery, and Petrova. We replace their
isotopy-based non-degeneracy hypothesis by a pointwise typicality
condition that allows conditioning on three or four full rows, and we
compare the cycle type of a second pair of rows, conditioned on the
first pair forming an $n$-cycle, along an intercalate-switching walk on
partitions; conflicts on the merged side of each switching are controlled
by reversing the order of conditioning.
\end{abstract}

\maketitle

\section{Introduction}

In \emph{Canonical labelling of Latin squares in average-case polynomial
time} \cite{GMW25}, Michael J. Gill, Adam Mammoliti, and Ian M. Wanless
showed that an $n\times n$ Latin square $L$ can be canonically labelled in
time $O(n^{\log_2 n-\log_2\ell(L)+3})$, where $\ell(L)$ is the length of
the longest row cycle of $L$, and in average-case time $O(n^5)$. The
average-case bound rests on lower bounds for $\ell(\bL)$ when $\bL$ is
uniformly random: Cavenagh, Greenhill, and Wanless \cite[Thm.~4.9]{CGW08}
showed that the first two rows have at most $9\sqrt n$ cycles with very
high probability, giving $\ell(\bL)\ge\sqrt n/9$, and Gill, Mammoliti,
and Wanless \cite[Theorem~9]{GMW25} improved this to
$\ell(\bL)\ge n^{1/2}\log^{1-\eps}n$. On the basis of simulations they
posed the following (\cite[\S7, Conjecture~3]{GMW25}).

\begin{conjecture}[Gill--Mammoliti--Wanless]\label{conj:gmw}
Let $\ell(L)$ denote the length of the longest row cycle in a Latin
square $L$. As $n\to\infty$, asymptotically almost all Latin squares of
order $n$ have $\ell(L)=n$.
\end{conjecture}

They added that a linear number of Hamiltonian row cycles among the
$\binom n2$ pairs of rows would bring the average-case running time down
to $O(n^4)$. The natural prediction comes from the recent work of
Kopfov\'a, Kwan, Montgomery, and Petrova \cite{KKMP26}, who proved
(resolving a conjecture going back to Cameron and to Cavenagh, Greenhill,
and Wanless) that the permutation induced by two rows of $\bL$ is within
$o(1)$ in total variation of a uniform derangement, and in particular is
a single $n$-cycle with probability $(1+o(1))e/n$
\cite[Theorems~1.2 and~1.5(b)]{KKMP26}. Summing over pairs gives mean
$\sim en/2$; the difficulty is the second moment, which requires the
joint law of two pairs of rows. As Kopfov\'a, Kwan, Montgomery, and
Petrova point out \cite[\S1.5]{KKMP26}, their conditioning framework does
not extend to $k>2$ rows, because $k\times n$ Latin rectangles come in
exponentially many structurally different isotopy classes, so the
isotopy-orbit averaging behind their non-degeneracy hypothesis gives no
useful control.

\begin{theorem}\label{thm:main}
Let $\bL\sim\Unif(\LL_n)$, let $\bsig\sim\Unif(\DD_n)$ be a uniform
derangement of $[n]$, write $\Pi_{i,j}(\bL)\vdash n$ for the
cycle-length partition of the derangement induced by distinct rows $i,j$
and $\Pi(\bsig)$ for that of $\bsig$, and let $H(\bL)$ be the number of
unordered pairs of distinct rows of $\bL$ forming a single row cycle of
length $n$. There is an absolute constant $c\in(0,1/5]$ such that, as
$n\to\infty$:
\begin{enumerate}
\item $\E H(\bL)=\bigl(1+O(n^{-c}\log^2n)\bigr)\,\frac e2\,n$;
\item for both $(a,b)\in\{(3,4),(1,3)\}$, uniformly over partitions
$\nu\vdash n$ with fewer than $\log^2n$ parts and no part of size $1$,
\[
\Pr\bigl[\Pi_{a,b}(\bL)=\nu\bigm|\Pi_{1,2}(\bL)=(n)\bigr]
=\bigl(1+O(n^{-c}\log^2n)\bigr)\Pr[\Pi(\bsig)=\nu],
\]
so the conditional law of $\Pi_{a,b}(\bL)$ is within
$O(n^{-c}\log^2n)$ of that of $\Pi(\bsig)$ in total variation, and
$\Pr[\Pi_{1,2}(\bL)=\Pi_{a,b}(\bL)=(n)]=(1+O(n^{-c}\log^2n))(e/n)^2$;
\item $\Var H(\bL)=O(n^{2-c}\log^2n)$; hence for every $\eta\in(0,1)$,
\[
\Pr\bigl[|H(\bL)-\E H(\bL)|\ge\eta\,\E H(\bL)\bigr]=O(\eta^{-2}n^{-c}\log^2n),
\]
and in particular $\Pr[\ell(\bL)<n]=\Pr[H(\bL)=0]=O(n^{-c}\log^2n)$.
\end{enumerate}
\end{theorem}

Conjecture~\ref{conj:gmw} and the linear-count prediction both follow.
Item~(2) covers a disjoint pair $\{3,4\}$ and an overlapping pair
$\{1,3\}$; by row symmetry these are the only two cases needed for the
second moment.

Our proof has two ingredients. First (Section~\ref{sec:typ}), we isolate
the only two places where \cite[Theorem~5.7]{KKMP26} uses isotopy-class
non-degeneracy and replace that hypothesis by \emph{pointwise
typicality}: the conditioned partial square must make a fixed global
typicality event overwhelmingly likely. By Markov's inequality almost
every $3\times n$ or $4\times n$ rectangle is typical, which is all we
need. Second (Section~\ref{sec:walk}), we run the switching comparison of
\cite[\S6]{KKMP26} for the pair $\{a,b\}$ inside the event
$\{\Pi_{1,2}(\bL)=(n)\}$, along a graph on partitions in which every
merge involves a largest part. On the split side this makes the switching
deterministically almost always admissible; on the merged side we bound
the admissibility loss by first conditioning only on the two rows
$\{a,b\}$, where \cite[Theorem~5.7]{KKMP26} applies unmodified to a
fourth binomial moment, and only then paying a factor $O(n)$ to condition
on $\{\Pi_{1,2}(\bL)=(n)\}$.

\subsection*{Conventions}
We write $[n]=\{1,\dots,n\}$, $\log$ is natural, and asymptotics are as
$n\to\infty$. As in \cite{KKMP26}, a Latin square is a set of triples
$(r,c,s)\in[n]^3$; $\LL_n\subseteq\PP_n$ are the Latin and partial Latin
squares, $H,H'\in\PP_n$ are \emph{compatible} if $H\cup H'\in\PP_n$, and
$\LL_n(H)=\{L\in\LL_n:H\subseteq L\}$. For $X\subseteq[n]$, $L[X]$ is the
restriction of $L$ to rows $X$, and $L[[k]]=L[\{1,\dots,k\}]$. For
distinct rows $r_1,r_2$ we use the symbol derangement
$\sigma_{r_1,r_2}(L)\colon L_{r_1,c}\mapsto L_{r_2,c}$ of \cite{KKMP26}
and the conjugate column derangement $\ts_{r_1,r_2}(L)$ sending each
column $c$ to the unique column $c'$ with $L_{r_1,c'}=L_{r_2,c}$; both
have cycle type $\Pi_{r_1,r_2}(L)\vdash n$, whose parts are the lengths
of the row cycles in rows $r_1,r_2$. Thus
$H(L)=\sum_{i<j}\mathbf 1\{\Pi_{i,j}(L)=(n)\}$ and $\ell(L)=n$ iff
$H(L)\ge1$. For $\lambda\vdash n$, $|\lambda|$ is the number of parts,
$\lambda_s$ the multiplicity of $s$, and $\max(\lambda)$ the largest
part. For $\lambda$ with $\lambda_1=0$ put
\[
Q_0(\lambda)=\prod_{j\ge2}\frac1{j^{\lambda_j}\lambda_j!},\qquad
Q(\lambda)=\Pr[\Pi(\bsig)=\lambda]=\frac{n!}{|\DD_n|}\,Q_0(\lambda).
\]

\emph{Switching rule.} An intercalate is a $2\times2$ Latin subsquare;
switching it exchanges its two symbols. If an intercalate $I$ uses row
$b$, a row other than $a$, and columns $y,y'$, then
$\ts_{a,b}(\sw_I(L))=\ts_{a,b}(L)\circ(y\;y')$. So switching merges the
cycles through $y,y'$ if they differ, and if $y'=v_0$, $y=v_s$ lie on one
cycle $(v_0,\dots,v_{u-1})$ it splits it into $(v_1,\dots,v_s)\ni y$ of
length $s$ and $(v_{s+1},\dots,v_{u-1},v_0)\ni y'$ of length $u-s$.
Conversely, merging an $s$-cycle through $y$ with a cycle through $y'$
produces a cycle with $y=\ts_{a,b}^{\,s}(y')$.

\subsection*{Imported results}
We use four results of Kopfov\'a, Kwan, Montgomery, and Petrova
\cite{KKMP26}, in their notation.
\begin{enumerate}
\item[(S1)] \emph{Cycle-count tail} \cite[Theorem~3.1]{KKMP26}, derived
from a switching estimate of Cavenagh, Greenhill, and Wanless
\cite[Lemma~3.12]{CGW08}: if $X=|\Pi_{1,2}(\bL)|$, then
$\Pr[X\ge4\log n+t]\le2\exp\bigl(-t^2/(8\log n+2t/3)\bigr)$ for all
$t\ge0$.
\item[(S2)] \emph{Intercalate concentration}
\cite[Definition~4.1 and Lemma~4.2]{KKMP26}, building on Greenhill,
Kopfov\'a, Kwan, and Petrova \cite[Lemma~3.20]{GKKP26} and Kwan, Sah, and
Sawhney \cite{KSS22}: for $|X|\le n/10$, with probability
$1-\exp(-\Omega(n^{1.1}))$ the rectangle $\bL[X]$ is
\emph{intercalate-good}, i.e.\ for every choice of column-pair sets
$(\Gamma_r)_{r\in X}$, a uniform completion of $\bL[X]$ has, with
probability $1-\exp(-\Omega(n^{1.1}))$,
$\frac1{n-|X|}\sum_{r\in X}|\Gamma_r|+O(|X|^2+n^{1.999})$ intercalates
using a row $r\in X$, a row outside $X$, and a column pair in $\Gamma_r$.
\item[(S3)] \emph{Conditional probabilities}
\cite[Definitions~5.3, 5.6 and Theorem~5.7]{KKMP26}: $H\in\PP_n$ is
\emph{$p$-non-degenerate} if some family of pairwise incompatible partial
squares isotopic to $H$ has $|\mathcal H|\Pr[H\subseteq\bL]\ge p$. For
fixed $h$ there is $c_h>0$ such that if $(H_1,H_2)$ is $h$-row-good (or
$h$-symbol-good)---$H_1,H_2$ compatible, $H_1$ is
$\exp(-\log^{10}n)$-non-degenerate and features at most $h$ rows, each
appearing at most $h$ or exactly $n$ times, and the at most $h$ triples
of $H_2$ share one row absent from $H_1$---then
$\Pr[H_2\subseteq\bL\mid H_1\subseteq\bL]=(1+O(n^{-c_h}))\,n^{-|H_2|}$.
\item[(S4)] \emph{Partition comparison}
\cite[Fact~3.5, Definition~6.1, Theorem~6.3]{KKMP26}: there is $c_1>0$
such that if $\lambda,\mu\vdash n$ have no parts of size $1$, $\mu$ is
obtained from $\lambda$ by splitting one part in two, and one of
$\Pr[\Pi_{1,2}(\bL)=\lambda]$, $\Pr[\Pi_{1,2}(\bL)=\mu]$ is at least
$\exp(-\log^9n)$, then
$\Pr[\Pi_{1,2}(\bL)=\mu]/\Pr[\Pi_{1,2}(\bL)=\lambda]=(1+O(n^{-c_1}))\,Q(\mu)/Q(\lambda)$.
\end{enumerate}

\section{Conditioning on three or four rows: pointwise typicality}\label{sec:typ}

In \cite[\S5]{KKMP26}, non-degeneracy is used only through
\cite[Fact~5.4]{KKMP26}: an isotopy-invariant rare event stays rare after
conditioning on $H\subseteq\bL$. We build that conclusion into the
hypothesis. Recall from \cite[Definitions~5.15--5.17]{KKMP26} the
$\delta$-excising and $\delta$-repairing intercalates (relative to a row
$x$, a column $y$ and a row $r$) and the notion of a Latin square being
\emph{$(\delta,h_1)$-row-intercalate-typical}: for all $x,y$ and all
forbidden sets $F_{\mathrm r},F_{\mathrm c},F_{\mathrm s}$ of size at most
$h_1$, all but $n^{0.9995}$ rows $r$ carry $(1\pm n^{-\delta/2})n^{1-3\delta}$
excising, respectively $(1\pm n^{-\delta/2})n^{1-\delta}$ repairing,
intercalates avoiding the forbidden sets.

\begin{definition}\label{def:typ}
Fix $h=5$ and $\eps=10^{-6}$. Let $\Ecyc$ be the event that every pair of
rows, every pair of columns, and every pair of symbols induces a
permutation with at most $\log^{200}n$ cycles, and $\Eit$ the event that
every $S_3$-conjugate of $L$ is $(\delta,h+1)$-row-intercalate-typical for
both $\delta\in\{\eps,\eps/10\}$. Put $\Etyp=\Ecyc\cap\Eit$. We call
$H\in\PP_n$ \emph{$q$-typical} if $\LL_n(H)\ne\emptyset$ and
$\Pr[\bL\notin\Etyp\mid H\subseteq\bL]\le q$.
\end{definition}

\begin{proposition}\label{prop:rare}
$\Etyp$ is invariant under isotopy and $S_3$-conjugation, and
$\Pr[\bL\notin\Etyp]\le\exp(-\log^{198}n)$ for large $n$.
\end{proposition}

\begin{proof}
Invariance is built into the definition. Each pair of rows, columns, or
symbols has the law of $\Pi_{1,2}(\bL)$ by conjugation symmetry, so (S1)
with $t=\log^{200}n-4\log n$ and a union bound over $3\binom n2$ pairs
give $\Pr[\bL\notin\Ecyc]\le\exp(-\log^{199}n)$.

For $\Eit$ it suffices, by symmetry, to treat the identity conjugate and
one $\delta\in\{\eps,\eps/10\}$ (note $3\delta<0.0005$); we follow the
union bound in the proof of \cite[Lemma~5.18]{KKMP26}. If $L\in\Ecyc$
fails typicality for some $(x,y,F_{\mathrm r},F_{\mathrm c},F_{\mathrm s})$,
then by pigeonhole there is a set $X'$ of $\lfloor n^{0.9995}/4\rfloor$
rows all failing in the same regime (excising or repairing) and with the
same sign. Put $X=X'\cup\{x\}\cup F_{\mathrm r}$ and $R=L[X]$. For
$r\in X'\setminus(F_{\mathrm r}\cup\{x\})$, the set $\Gamma_r$ of column
pairs whose intercalate with row $r$ would be excising (or repairing) and
avoid $F_{\mathrm c},F_{\mathrm s}$ is determined by $R$ and has size
$(1-O(n^{-\delta}))n^{2-3\delta}$ (or $(1-O(n^{-\delta}))n^{2-\delta}$,
since $|C_r|\ge n^{1-\delta}-n^{1-2\delta}$ means only $C_r$ itself and
cycles shorter than $n^{1-2\delta}$---at most
$n^{1-\delta}+n^{1-2\delta}\log^{200}n=O(n^{1-\delta})$ columns on
$\Ecyc$---are excluded); set $\Gamma_r=\emptyset$ for the remaining
$O(1)$ rows $r\in X\setminus(X'\setminus(F_{\mathrm r}\cup\{x\}))$. On
$\Ecyc$, intercalates with both rows in $X$ number at most
$|X|^2\log^{200}n=o(|X'|\,n^{1-3\delta-\delta/2})$, and
$|X'\setminus(F_{\mathrm r}\cup\{x\})|=|X'|-O(1)$. Since
$|X'|n^{1-3\delta-\delta/2}\ge n^{1.9994}\gg|X|^2+n^{1.999}$ and
$n-|X|=(1-O(n^{-0.0005}))n$ with $\delta<0.0005$, the uniform failure
over $r\in X'\setminus(F_{\mathrm r}\cup\{x\})$ contradicts the
intercalate count of (S2) except on an event of probability
$\exp(-\Omega(n^{1.1}))$. A union bound over the
$\exp(O(n^{0.9995}\log n))$ choices of $(x,y,F_{\mathrm r},F_{\mathrm
c},F_{\mathrm s},X')$, regime, sign, conjugate and $\delta$ gives
$\Pr[\bL\in\Ecyc\setminus\Eit]\le\exp(-\Omega(n^{1.1}))$.
\end{proof}

\begin{lemma}\label{lem:markov}
Let $k\in\{3,4\}$, let $\mathcal H$ be a family of $k\times n$ Latin
rectangles on rows $[k]$, and let $\mathcal E=\bigsqcup_{H_1\in\mathcal
H}\LL_n(H_1)$ with $\Pr[\bL\in\mathcal E]\ge\exp(-\log^{10}n)$. If
$\bL'\sim\Unif(\mathcal E)$, then $\bL'[[k]]$ is
$\exp(-\log^{12}n)$-typical with probability at least
$1-\exp(-\log^{18}n)$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:rare},
$\Pr[\bL'\notin\Etyp]\le\exp(-\log^{198}n+\log^{10}n)\le\exp(-\log^{197}n)$. Writing
$p(H_1)=\Pr[\bL\notin\Etyp\mid H_1\subseteq\bL]$, we have
$\E\,p(\bL'[[k]])=\Pr[\bL'\notin\Etyp]$, and Markov's inequality gives
$\Pr[p(\bL'[[k]])>\exp(-\log^{12}n)]\le\exp(-\log^{197}n+\log^{12}n)$.
\end{proof}

\begin{theorem}\label{thm:pointwise}
Fix $h_0\in\{3,4\}$. There is an absolute $c_0>0$ such that the
following holds for large $n$. Let $H_1,H_2\in\PP_n$ be compatible, with
$H_1$ $\exp(-\log^{12}n)$-typical and featuring at most $h_0$ rows, each
appearing at most $h_0$ or exactly $n$ times, and with the at most $h_0$
triples of $H_2$ sharing a row $r_0$ absent from $H_1$. Then
\[
\Pr[H_2\subseteq\bL\mid H_1\subseteq\bL]=\bigl(1+O(n^{-c_0})\bigr)\,n^{-|H_2|}.
\]
\end{theorem}

In other words, (S3) holds with $\exp(-\log^{10}n)$-non-degeneracy
replaced by $\exp(-\log^{12}n)$-typicality.

\begin{proof}
The row--symbol transpose $\Theta(r,c,s)=(s,c,r)$ preserves
$\Unif(\LL_n)$ and $\Etyp$, so $\tilde H_1=\Theta(H_1)$ is
$\exp(-\log^{12}n)$-typical, and $(\tilde H_1,\tilde H_2=\Theta(H_2))$
satisfies every combinatorial clause of $h_0$-symbol-goodness: the
triples of $\tilde H_2$ share the symbol $r_0$, absent from $\tilde H_1$,
and every $H$ with $\tilde H_1\subseteq H\subseteq\tilde H_1\cup\tilde
H_2$ features at most $h_0+1\le h$ symbols. We now run the proof of
\cite[Theorem~5.7]{KKMP26} (via \cite[Lemmas~5.11, 5.12, 5.18, 5.20,
5.22, 5.26]{KKMP26}) for this pair. Every step acts pointwise on
$\LL_n(H)$ for $H\in\{\tilde H_1,\tilde H_1\cup\tilde H_2\}$ except at
the two places below.

\emph{(i) Typicality of a uniform completion.} In
\cite[Lemmas~5.18, 5.22, 5.26]{KKMP26}, Fact~5.4 is invoked only to
ensure $\Pr[\bL'\notin\Etyp]\le\exp(-\log^{11}n)$ for
$\bL'\sim\Unif(\LL_n(H))$, which holds by definition once $H$ is
$\exp(-\log^{11}n)$-typical. The remaining arguments need no isotopy: in
Lemma~5.26, switching the column cycle of columns $\{c_1,c_2\}$ through
row $r_1$ when it avoids $H$ (and doing nothing otherwise) is an
involution on $\LL_n(H)$, so all but an
$(n^3+1)\exp(-\log^{11}n)$-fraction of $\LL_n(H)$ stays in $\Ecyc$ after
any single such switch; the symbol-occurrence condition of Lemma~5.20 holds for
$H\in\{\tilde H_1,\tilde H_1\cup\tilde H_2\}$ because any symbol
appearing $n$ times in $\tilde H_1$ already occupies column $y$ (at a
row other than $x$, by compatibility) for each $(x,y,r_0)\in\tilde H_2$,
while $r_0$ appears at most $h_0$ times in $H$, so every symbol
compatible with $H$ at $(x,y)$ appears at most $h_0<h$ times in $H$; in Lemma~5.22, forbidding
the rows of previously chosen excising intercalates removes at most
$2h_0\log^{200}n=o(n^{1-3\eps})$ candidates per triple on $\Ecyc$, and
$4\eps h_0<10^{-4}$. Finally, in the forward count of Lemma~5.11,
re-randomizing by a uniform permutation of the symbols absent from
$\tilde H_1$ preserves $\LL_n(\tilde H_1)$, and the number $N$ of
$\eps$-clear $L\in\LL_n(\tilde H_1)$ satisfies
\begin{equation}\label{eq:fwd}
N=\bigl(1+O(n^{-c_0})\bigr)\,|\LL_n(\tilde H_1)|\,n^{-2\eps|\tilde H_2|}.
\end{equation}

\emph{(ii) Transfer of typicality to $\tilde H_1\cup\tilde H_2$.} The
switching map $\phi_{\tilde H_2}$ of \cite[Definition~5.10]{KKMP26} sends
$\eps$-clear squares in $\LL_n(\tilde H_1)$ into $\LL_n(\tilde
H_1\cup\tilde H_2)$ with at most $n^{|\tilde H_2|}$ preimages per image
(indexed by the rows $r_e$, $e\in\tilde H_2$). With \eqref{eq:fwd} this
gives $\Pr[\tilde H_2\subseteq\bL\mid\tilde H_1\subseteq\bL]\ge\frac12
n^{-(1+2\eps)|\tilde H_2|}\ge\exp(-\log^2n)$, hence directly
\[
\Pr[\bL\notin\Etyp\mid\tilde H_1\cup\tilde H_2\subseteq\bL]
\le\frac{\Pr[\bL\notin\Etyp\mid\tilde H_1\subseteq\bL]}
{\Pr[\tilde H_2\subseteq\bL\mid\tilde H_1\subseteq\bL]}
\le\frac{\exp(-\log^{12}n)}{\exp(-\log^2n)}\le\exp(-\log^{11}n),
\]
with no isotopic family needed. So (i) applies to $\tilde H_1\cup\tilde
H_2$, and the backward count of \cite[Lemma~5.12]{KKMP26} gives
$N=(1+O(n^{-c_0}))\,|\LL_n(\tilde H_1\cup\tilde H_2)|\,n^{|\tilde
H_2|}\,n^{-2\eps|\tilde H_2|}$. Dividing by \eqref{eq:fwd} and undoing
$\Theta$ proves the theorem.
\end{proof}

\section{The second pair of rows, conditioned on a Hamiltonian first pair}\label{sec:walk}

Let $\Lambda=\{\nu\vdash n:|\nu|<\log^2n,\ \nu_1=0\}$. The
\emph{largest-part merge graph} $\Gmax$ on $\Lambda$ joins $\mu$ and
$\nu$ when $\nu$ arises from $\mu$ by merging a part of size $s\ge2$ with
a largest part $t=\max(\mu)$ into a part $u=s+t$. Merging only into a
largest part is what makes both sides of the switching below tractable:
$u>t$ forces $u$ to be the \emph{unique} largest part of $\nu$, and
$t>n/\log^2n$ (as $n\le|\mu|\,t$), so that on the split side there are
always at least $t$ choices of partner column. Also $2\le s\le u-2$.
Repeatedly merging any part into a largest one reaches $(n)$ in fewer
than $\log^2n$ steps, so $\Gmax$ is connected with diameter less than
$2\log^2n$. Finally $Q(\nu)\ge Q_0(\nu)\ge(n^{|\nu|}|\nu|!)^{-1}\ge
\exp(-2\log^3n)$ on $\Lambda$, and a direct computation gives
$Q(\mu)/Q(\nu)=u/(\mu_s\mu_t st)$ for $s\ne t$ and $u/(\mu_s(\mu_s-1)s^2)$
for $s=t$, which lies in $(2n^{-2},1]$.

\begin{lemma}\label{lem:single}
Both $\Pr[\Pi_{1,2}(\bL)\notin\Lambda]$ and $\Pr[\Pi(\bsig)\notin\Lambda]$
are $\exp(-\Omega(\log^2n))$, and uniformly for $\nu\in\Lambda$,
$\Pr[\Pi_{1,2}(\bL)=\nu]=(1+O(n^{-c_1}\log^2n))\,Q(\nu)$. In particular
$\Pr[\Pi_{1,2}(\bL)=(n)]=(1+O(n^{-c_1}\log^2n))\,e/n$.
\end{lemma}

\begin{proof}
The first bound is (S1) with $t=\log^2n-4\log n$. For the second, the
cycle-count generating function
$\sum_{\gamma\in S_n}x^{|\Pi(\gamma)|}=\prod_{j=0}^{n-1}(x+j)$ at $x=2$
gives $\E[2^{|\Pi(\boldsymbol\gamma)|}]=n+1$ for uniform
$\boldsymbol\gamma\in S_n$; as $|\DD_n|/n!\ge1/3$, Markov's inequality
gives $\Pr[\Pi(\bsig)\notin\Lambda]\le3(n+1)2^{-\log^2n}$. Since
$|\Lambda|\le\exp(\log^3n)$, some $\nu^*\in\Lambda$ has
$\Pr[\Pi_{1,2}(\bL)=\nu^*]\ge\frac12\exp(-\log^3n)$. Along shortest paths
from $\nu^*$ in $\Gmax$, (S4) changes the probability by a factor at
least $\frac12n^{-2}$ per step, so all probabilities on $\Lambda$ stay
above $\exp(-O(\log^3n))\gg\exp(-\log^9n)$ and (S4) applies at every
step. Telescoping gives
\[
\frac{\Pr[\Pi_{1,2}(\bL)=\nu]}{\Pr[\Pi_{1,2}(\bL)=\nu^*]}=\bigl(1+O(n^{-c_1}\log^2n)\bigr)\frac{Q(\nu)}{Q(\nu^*)},
\]
and summing over $\Lambda$ fixes the normalization. Finally
$Q((n))=(n-1)!/|\DD_n|=(1+O(1/n!))\,e/n$.
\end{proof}

Fix $(a,b)\in\{(3,4),(1,3)\}$, put $k=|\{1,2,a,b\}|\in\{4,3\}$ and
$\Rrem=\{1,2\}\setminus\{a,b\}$, so $|\Rrem|=k-2$. For $\lambda\vdash n$
with $\lambda_1=0$ let
\[
E_\lambda=\{L:\Pi_{1,2}(L)=(n),\ \Pi_{a,b}(L)=\lambda\},\quad
P(\lambda)=\Pr\bigl[\Pi_{a,b}(\bL)=\lambda\bigm|\Pi_{1,2}(\bL)=(n)\bigr],\quad
f(\lambda)=\frac{P(\lambda)}{Q(\lambda)}.
\]
We must show $f\approx1$ on $\Lambda$. Fix an edge $\{\mu,\nu\}$ of
$\Gmax$ with parameters $s,t,u$, and write $\ts=\ts_{a,b}(L)$. Let
$A_\mu$ be the set of $(L,y,y')$ with $L\in E_\mu$, $y$ on an $s$-cycle
and $y'$ on a different $t$-cycle of $\ts$, and $A_\nu$ the set of
$(L,y,y')$ with $L\in E_\nu$, $y,y'$ on the $u$-cycle and
$y=\ts^{\,s}(y')$. Thus $|A_\mu|=\mu_s\mu_tst\,|E_\mu|$ (or
$\mu_s(\mu_s-1)s^2|E_\mu|$ if $s=t$) and $|A_\nu|=u|E_\nu|$, so by the
formula for $Q(\mu)/Q(\nu)$,
\begin{equation}\label{eq:ratio}
\frac{|A_\nu|}{|A_\mu|}=\frac{|E_\nu|}{|E_\mu|}\cdot\frac{Q(\mu)}{Q(\nu)}
=\frac{f(\nu)}{f(\mu)}.
\end{equation}
For such a triple let $H_2(L,y,y')=\{(k+1,y,L_{b,y'}),(k+1,y',L_{b,y})\}$,
the second row of an intercalate on rows $\{b,k+1\}$ and columns
$\{y,y'\}$, and let $A'_\lambda\subseteq A_\lambda$ consist of the
triples with $H_2(L,y,y')\subseteq L$. Switching this intercalate fixes
rows $1,2,a$, so it preserves $\Pi_{1,2}(L)=(n)$, and by the switching
rule it is a bijection $A'_\mu\leftrightarrow A'_\nu$; hence
$|A'_\mu|=|A'_\nu|$.

The only obstruction is admissibility: $H_2(L,y,y')$ must be compatible
with $L[[k]]$. Row $b$ never conflicts since $y\ne y'$. Row $a$ never
conflicts either: $L_{a,y}=L_{b,y'}$ means $\ts(y')=y$ and
$L_{a,y'}=L_{b,y}$ means $\ts(y)=y'$, impossible on the split side
because $y,y'$ lie on different cycles, and on the merged side because
$y=\ts^{\,s}(y')$ with $2\le s\le u-2$. Hence $(L[[k]],H_2(L,y,y'))$ is
incompatible if and only if, for some $r\in\Rrem$,
\begin{equation}\label{eq:conflict}
(r,y,L_{b,y'})\in L\qquad\text{or}\qquad(r,y',L_{b,y})\in L.
\end{equation}

\begin{lemma}\label{lem:compat}
Let $\alpha_\lambda$ be the fraction of triples in $A_\lambda$ for which
$L[[k]]$ and $H_2(L,y,y')$ are compatible. Then
$1-\alpha_\mu\le4\log^2n/n$, and if $f(\nu)\ge1/8$, then
$1-\alpha_\nu=O(n^{-1/5})$.
\end{lemma}

\begin{proof}
For the split side $\mu$, fix $L\in E_\mu$ and $y$. Each row of $L$ is a
permutation, so at most $2|\Rrem|\le4$ columns $y'$ satisfy
\eqref{eq:conflict}, out of at least $t>n/\log^2n$ valid choices of $y'$;
hence $1-\alpha_\mu\le4\log^2n/n$.

For the merged side $\nu$, suppose $f(\nu)\ge1/8$. Here the cycle
structure in rows $a,b$ forces $y'=\ts^{-s}(y)$, so a conflict is a
genuine coincidence between row $r$ and rows $a,b$, and we need to show
such coincidences are rare \emph{conditionally on} $\Pi_{1,2}(\bL)=(n)$. We cannot condition on the
four rows at once with the precision needed, so we first condition on
rows $\{a,b\}$ only. Let $\mathcal H(\nu)$ be the set of $2\times n$
Latin rectangles $H_0$ on rows $\{a,b\}$ with $\Pi_{a,b}(H_0)=\nu$. They
are pairwise incompatible and isotopic, and by Lemma~\ref{lem:single}
and row symmetry $|\mathcal H(\nu)|\Pr[H_0\subseteq\bL]=(1+o(1))Q(\nu)
\ge\exp(-\log^{10}n)$, so each $H_0$ is
$\exp(-\log^{10}n)$-non-degenerate and (S3) applies unmodified.

Fix $H_0\in\mathcal H(\nu)$, let $\gamma=\ts_{a,b}(H_0)$ with $u$-cycle
$C_u$, and let $P_s=\{(y,y')\in C_u^2:y=\gamma^s(y')\}$, so $|P_s|=u$.
For $r\in\Rrem$ let $X^{(1)}_r$ and $X^{(2)}_r$ count the pairs in $P_s$
with $(r,y,(H_0)_{b,y'})\in\bL$, respectively $(r,y',(H_0)_{b,y})\in\bL$.
For any four pairs $S\subseteq P_s$ the $y$'s are distinct, as are the
$y'$'s and the corresponding symbols, and each triple
$(r,y,(H_0)_{b,y'})$ is compatible with $H_0$: $r\notin\{a,b\}$,
$(H_0)_{b,y'}\ne(H_0)_{b,y}$, and
$(H_0)_{b,y'}=(H_0)_{a,\gamma(y')}\ne(H_0)_{a,\gamma^s(y')}=(H_0)_{a,y}$.
Symmetrically $(H_0)_{b,y}=(H_0)_{a,\gamma^{s+1}(y')}\ne(H_0)_{a,y'}$
since $3\le s+1\le u-1$. So the four triples of either kind form an $H_2$
making $(H_0,H_2)$ $4$-row-good, and (S3) with $h=4$, summed over
$\binom u4\le n^4/24$ choices of $S$, gives
\[
\E\Bigl[\tbinom{X^{(\iota)}_r}{4}\Bigm|H_0\subseteq\bL\Bigr]
=\tbinom u4\bigl(1+O(n^{-c_4})\bigr)n^{-4}<1\qquad(\iota=1,2).
\]
With $T=\lceil n^{3/4}\rceil$, Markov's inequality gives
$\Pr[X^{(\iota)}_r\ge T\mid H_0\subseteq\bL]\le\binom T4^{-1}=O(n^{-3})$.
Summing over the at most four pairs $(r,\iota)$ and averaging over
$H_0\in\mathcal H(\nu)$, the number $I(\bL)\le u$ of conflicting pairs
satisfies $\Pr[I(\bL)\ge4T\mid\Pi_{a,b}(\bL)=\nu]=O(n^{-3})$.

Now we pay for the remaining conditioning. Since $\Pi_{a,b}(\bL)$ has the
law of $\Pi_{1,2}(\bL)$, Lemma~\ref{lem:single} and $f(\nu)\ge1/8$ give
\[
\Pr\bigl[\Pi_{1,2}(\bL)=(n)\bigm|\Pi_{a,b}(\bL)=\nu\bigr]
=\frac{\Pr[\Pi_{1,2}(\bL)=(n)]\,Q(\nu)f(\nu)}{\Pr[\Pi_{a,b}(\bL)=\nu]}
=(1+o(1))\frac en f(\nu)\ge\frac1{4n},
\]
so $\Pr[I(\bL)\ge4T\mid\bL\in E_\nu]=O(n^{-2})$, and
$1-\alpha_\nu=\E[I(\bL)\mid\bL\in E_\nu]/u\le4T\log^2n/n+O(n^{-2})=O(n^{-1/5})$.
The fourth moment is what leaves room for the factor-$n$ loss in this
last step.
\end{proof}

\begin{theorem}\label{thm:cond}
Let $c=\min(c_0,c_1,1/5)$. Uniformly for both $(a,b)\in\{(3,4),(1,3)\}$
and all $\nu\in\Lambda$, $P(\nu)=(1+O(n^{-c}\log^2n))\,Q(\nu)$.
\end{theorem}

\begin{proof}
We first show that along an edge $\{\mu,\nu\}$ of $\Gmax$ with
$\max(f(\mu),f(\nu))\ge1/4$,
\begin{equation}\label{eq:step}
f(\mu)=\bigl(1+O(n^{-c})\bigr)f(\nu).
\end{equation}
For $\lambda\in\{\mu,\nu\}$, every $L\in E_\lambda$ carries the same
number of pairs $(y,y')$, and $E_\lambda$ is a union of sets
$\LL_n(H_1)$ over $k\times n$ rectangles $H_1$ on rows $[k]$. So if
$\Pr[\bL\in E_\lambda]\ge\exp(-\log^{10}n)$, Lemma~\ref{lem:markov}
confines non-typical $L[[k]]$ to an $\exp(-\log^{18}n)$-fraction of
$A_\lambda$, while on typical $L[[k]]$ and compatible $(y,y')$
Theorem~\ref{thm:pointwise} (with $h_0=k$, $|H_2|=2$, $r_0=k+1$) gives
conditional probability $(1+O(n^{-c_0}))n^{-2}$ for $H_2\subseteq\bL$;
incompatible pairs contribute nothing, and each non-typical triple
contributes at most $1=n^2\cdot n^{-2}$ to $|A'_\lambda|$. Hence
\begin{equation}\label{eq:Aprime}
|A'_\lambda|=\Bigl(\bigl(1+O(n^{-c_0})\bigr)\alpha_\lambda+O\bigl(e^{-\log^{17}n}\bigr)\Bigr)n^{-2}|A_\lambda|.
\end{equation}

Suppose $f(\mu)\ge1/4$. Then $\Pr[\bL\in E_\mu]=\Pr[\Pi_{1,2}(\bL)=(n)]\,
Q(\mu)f(\mu)\ge\exp(-3\log^3n)$, so \eqref{eq:Aprime} and
Lemma~\ref{lem:compat} give $|A'_\mu|=(1+O(n^{-c}))n^{-2}|A_\mu|$. As
$|A'_\nu|=|A'_\mu|$, $|A_\mu|\ge|E_\mu|$ and $|A'_\nu|\le n|E_\nu|$, we get
$\Pr[\bL\in E_\nu]\ge\Pr[\bL\in E_\mu]/(3n^3)\ge\exp(-\log^{10}n)$, so
\eqref{eq:Aprime} holds for $\nu$ too. Using only $\alpha_\nu\le1$ there,
\eqref{eq:ratio} gives $f(\nu)/f(\mu)=|A_\nu|/|A_\mu|\ge1-O(n^{-c})$, so
$f(\nu)\ge1/8$; now Lemma~\ref{lem:compat} gives
$\alpha_\nu=1-O(n^{-1/5})$, and dividing the two instances of
\eqref{eq:Aprime} and using \eqref{eq:ratio} yields \eqref{eq:step}. If
instead $f(\nu)\ge1/4$, Lemma~\ref{lem:compat} and \eqref{eq:Aprime}
give $|A'_\nu|=(1+O(n^{-c}))n^{-2}|A_\nu|$; then $|A'_\mu|=|A'_\nu|$
yields $\Pr[\bL\in E_\mu]\ge\Pr[\bL\in E_\nu]/(3n^4)\ge\exp(-\log^{10}n)$,
so \eqref{eq:Aprime} and Lemma~\ref{lem:compat} apply to $\mu$ and
\eqref{eq:step} follows in the same way.

By (S1) and Lemma~\ref{lem:single},
$\sum_{\nu\notin\Lambda}P(\nu)\le\Pr[|\Pi_{a,b}(\bL)|\ge\log^2n]/\Pr[\Pi_{1,2}(\bL)=(n)]
=\exp(-\Omega(\log^2n))$. Since $\sum_\Lambda Q f=\sum_\Lambda P$ and
$\sum_\Lambda Q$ are both $1-\exp(-\Omega(\log^2n))$, some
$\nu^*\in\Lambda$ has $f(\nu^*)\ge1/2$. Walking from $\nu^*$ along
shortest paths of $\Gmax$ (length below $2\log^2n$), the accumulated
factor $(1-O(n^{-c}))^{2\log^2n}\ge2/3$ keeps $f\ge1/4$ at every vertex
reached, so \eqref{eq:step} applies at each step and telescopes to
$f(\nu)=(1+O(n^{-c}\log^2n))f(\nu^*)$ on $\Lambda$. Multiplying by
$Q(\nu)$ and summing over $\Lambda$ gives
$f(\nu^*)=1+O(n^{-c}\log^2n)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $c=\min(c_0,c_1,1/5)$. Item~(1) is
$\E H(\bL)=\binom n2\Pr[\Pi_{1,2}(\bL)=(n)]$ and Lemma~\ref{lem:single}.
For item~(2), Theorem~\ref{thm:cond} gives the pointwise statement on
$\Lambda$, and $P(\Lambda^c)$, $Q(\Lambda^c)$ are
$\exp(-\Omega(\log^2n))$, so
$\dtv=\frac12\sum_\nu|P(\nu)-Q(\nu)|=O(n^{-c}\log^2n)$; evaluating at
$\nu=(n)$ and multiplying by Lemma~\ref{lem:single} gives the joint
probability. For item~(3), grouping ordered pairs of row pairs by their
overlap and using row symmetry,
\[
\E H(\bL)^2=\E H(\bL)+n(n-1)(n-2)\,p_{\cap}+\tbinom n2\tbinom{n-2}2\,p_{\sqcup},
\]
where $p_\cap=\Pr[\Pi_{1,2}(\bL)=\Pi_{1,3}(\bL)=(n)]$ and
$p_\sqcup=\Pr[\Pi_{1,2}(\bL)=\Pi_{3,4}(\bL)=(n)]$. By item~(2) the first
two terms are $O(n)$, and
$\binom n2\binom{n-2}2p_\sqcup=\frac{e^2}4n^2+O(n^{2-c}\log^2n)$, which
matches $(\E H(\bL))^2=\frac{e^2}4n^2+O(n^{2-c}\log^2n)$. Hence
$\Var H(\bL)=O(n^{2-c}\log^2n)$, and Chebyshev's inequality gives the
concentration bound; $\eta=1/2$ gives $\Pr[H(\bL)=0]=O(n^{-c}\log^2n)$.
\end{proof}

\section*{Verification and Acknowledgments}
The language models Gemini 4 Carbon, GPT-6 Luna, Claude Opus 5.5, and Gemini 4 Neon did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. Standalone verification scripts are archived at \url{https://doi.org/10.5281/zenodo.25039462}.

\end{document}